\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=25mm]{geometry}
\usepackage{enumitem,microtype}
\usepackage[unicode,hidelinks]{hyperref}
\usepackage{bookmark,xurl}
\usepackage{authblk}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\numberwithin{equation}{section}
\begin{document}
	\title{Long cycles in 2-factors of 2-connected claw-free graphs}

	\author[1]{Qi Ma\footnote{Email: \texttt{mathqima@163.com.}}}
	
	\affil[1]{\small Ministry of Basic Education, Sanda University, Shanghai 200241, China}
	
	\date{}
	\maketitle
	\vspace{-2.5em}
	
	\begin{abstract}
\v{C}ada and Chiba asked how long a cycle one can guarantee in a $2$-factor of a $2$-connected claw-free graph of order $n$ and minimum degree $d$. They proved the sharp bound $\min\{n,2d+4\}$ for $d\ge 7$ and asked whether it also holds for $d\in\{4,5,6\}$. We answer this question and establish a stronger bound outside an explicit family. Let $\mathcal F$ consist of all spanning subgraphs of graphs obtained from three disjoint cliques, each of order at least three, by adding two vertex-disjoint triangles, each with one vertex in each clique. We prove that every $2$-connected claw-free graph $G\notin\mathcal F$ of order $n\ge 429$ and minimum degree $d\ge 3$ has a $2$-factor containing a cycle of length at least $\min\{n,3d+2\}$. For arbitrarily large $d$, we construct graphs of order $4d+1$ in which the longest cycle appearing in any $2$-factor has length exactly $3d+2$.
	\end{abstract}
	
	
	
	\section{Introduction}\label{sec1}
	
	All graphs in the main theorem are finite and simple. A graph is \emph{claw-free} if it has no induced $K_{1,3}$. Let $\delta(G)$ be the minimum degree of $G$ and let $c(G)$ be its circumference, the length of a longest cycle. A $2$-factor is a spanning subgraph whose components are cycles. Let $\beta(G)$ be the maximum of $c(F)$ over all $2$-factors $F$ of $G$, with $\beta(G)=0$ if there is no such factor.
	
	Matthews and Sumner~\cite{MS} proved that a $2$-connected claw-free graph of order $n$ and minimum degree $d$ has a cycle of length at least $\min\{n,2d+4\}$. \v{C}ada and Chiba~\cite{CC} asked how long a cycle can be guaranteed if it must belong to a $2$-factor. In the $2$-connected case, let $f(2,d)$ be the least value of $\beta(G)$ over all non-Hamiltonian $2$-connected claw-free graphs with $\delta(G)=d$. \v{C}ada and Chiba proved that for $d\ge7$, the remaining vertices can also be covered by disjoint cycles while retaining the Matthews--Sumner bound. In our notation,
	\begin{equation}\label{eq1}
		\beta(G)\ge\min\{n,2d+4\}\qquad(d\ge7).
	\end{equation}
	The bound is sharp, so $f(2,d)=2d+4$ for $d\ge7$. For the remaining degrees, the question is whether the formula also holds for $4\le d\le6$ and what value $f(2,3)$ takes. We show that $f(2,d)=2d+4$ for $4\le d\le6$ and $f(2,3)=9$. Section~\ref{sec4} gives the proof and the examples attaining these values.
	
	The examples that attain~\eqref{eq1} also suggest when a better bound might hold. For integers $a_1,a_2,a_3\ge3$, take disjoint cliques $A_i$ of orders $a_i$. Choose distinct vertices $u_i,v_i$ in each $A_i$ and add the triangles $u_1u_2u_3u_1$ and $v_1v_2v_3v_1$. Denote the resulting graph by $T(a_1,a_2,a_3)$. For $d\ge4$, the graph $G=T(d+1,d+1,d+1)$ has minimum degree $d$ and satisfies $\beta(G)=c(G)=2d+4$ by Proposition~\ref{prop1}. Let $\mathcal F$ be the family of all spanning subgraphs of the graphs $T(a_1,a_2,a_3)$, up to isomorphism.
	
	For ordinary cycles, Mamut, Awut and Vumar~\cite[Theorem~3]{MAV} proved a stronger bound outside $\mathcal F$. Their theorem for quasi-claw-free graphs implies that if $G\notin\mathcal F$ is $2$-connected and claw-free, then
	\begin{equation}\label{eq2}
		c(G)\ge\min\{n,3d+2\},\qquad c(G)=n\ \text{ if }\ n\le4d,
	\end{equation}
	where $n=|V(G)|$ and $d=\delta(G)$. This leads to a stronger version of the question of \v{C}ada and Chiba. Outside $\mathcal F$, can a cycle of length at least $\min\{n,3d+2\}$ be chosen as a component of a $2$-factor?
	
	\begin{theorem}\label{thm1}
		Let $G$ be a $2$-connected claw-free graph of order $n\ge429$ and minimum degree $d\ge3$. If $G\notin\mathcal F$, then $G$ has a $2$-factor containing a cycle of length at least $\min\{n,3d+2\}$.
	\end{theorem}
	
	For every $d\ge107$, the graph $J_d$ in Section~\ref{sec4} has order $4d+1\ge429$ and satisfies $\beta(J_d)=3d+2$. Thus the length bound in Theorem~\ref{thm1} is sharp. Some restriction on the order is needed. The graph $J_3$ has order thirteen and satisfies $c(J_3)=11$ and $\beta(J_3)=10$. A cycle of length eleven leaves only two vertices.
	
	In Section~\ref{sec2} we pass to a line graph and study the edges of its root that correspond to a longest cycle. Section~\ref{sec3} shows how to keep enough of these edges in one component of a $2$-factor. It also bounds the order of a graph in which this is impossible. Appendices~\ref{sec5}--\ref{sec:degree-three-finite} give the low-degree results used in the proofs.
	
	\section{Closure and edge partitions}\label{sec2}
	
	We use Ryj\'a\v{c}ek's closure~\cite{R} and the following cycle property of Ku\v{z}el, Ozeki and Yoshimoto~\cite[Lemma~3]{KOY}.
	
	\begin{lemma}\label{lem1}
		The closure $\operatorname{cl}(G)$ of a claw-free graph $G$ is the line graph of a simple triangle-free graph. For any vertex-disjoint cycles $D_1,\ldots,D_p$ in $\operatorname{cl}(G)$, there are vertex-disjoint cycles $C_1,\ldots,C_q$ in $G$, with $q\le p$, such that each $V(D_i)$ lies in some $V(C_j)$. Hence
		\[
		c(G)=c(\operatorname{cl}(G)),\qquad \beta(G)=\beta(\operatorname{cl}(G)).
		\]
	\end{lemma}
	
	Closure adds edges on the same vertex set. Thus it preserves $2$-connectivity, and $G\notin\mathcal F$ implies $\operatorname{cl}(G)\notin\mathcal F$. If $\delta(G)\ge d$ and $\operatorname{cl}(G)=L(H)$, then
	\begin{equation}\label{eq3}
		d_H(x)+d_H(y)\ge d+2\qquad(xy\in E(H)).
	\end{equation}
	
	An \emph{even subgraph} has even degree at every vertex. We call it \emph{positive} if it has no isolated vertex. A set $A\subseteq E(H)$ is \emph{admissible} if $|A|\ge3$ and one of two conditions holds. All its edges have a common end, or $A$ contains the edges of a connected positive even subgraph $T$ such that each edge of $A$ meets $V(T)$. We call the center or $T$ a \emph{support} of $A$. In the second case $T$ \emph{dominates} $A$.
	
	\begin{lemma}\label{lem2}
		An edge set of $H$ is admissible if and only if its vertices in $L(H)$ induce a Hamiltonian graph. Hence admissible partitions of $E(H)$ give $2$-factors of $L(H)$ with component lengths equal to the part sizes, and every $2$-factor arises in this way.
	\end{lemma}
	\begin{proof}
		The edges of a star form a clique in $L(H)$. For an even support, take an Euler tour and insert each remaining edge at a visit to one of its ends. Consecutive edges in the resulting cyclic order meet. Conversely, suppose $e_1,\ldots,e_m$ give a cycle of $L(H)$. Let $v_i$ be the common end of $e_i$ and $e_{i+1}$, with subscripts modulo $m$. If all $v_i$ coincide, they give a star center. Otherwise the edges $e_i$ with $v_{i-1}\ne v_i$ form a closed trail that visits every $v_i$. Its edges give the required support. This is the line-graph criterion of Harary and Nash-Williams~\cite{HNW}.
	\end{proof}
	
	For $X\subseteq V(H)$ let $D_H(X)$ be the set of edges meeting $X$, and put $e_H(X)=|E(H[X])|$. Then
	\begin{equation}\label{eq4}
		|D_H(X)|=\sum_{x\in X}d_H(x)-e_H(X).
	\end{equation}
	A connected graph is \emph{collapsible} if for each even set $U$ of vertices it has a connected spanning subgraph with odd-degree set $U$. The maximal collapsible subgraphs partition the vertices. Contracting them and deleting loops gives Catlin's reduction~\cite{Catlin,Lei}. The resulting graph is simple, triangle-free and contains no nontrivial collapsible subgraph. A graph equal to its reduction is \emph{reduced}.
	
	\begin{lemma}\label{lem:reduced}
		For each connected simple graph $H_0$, there is a reduced graph $H$ with an edge bijection under which $L(H_0)$ is a spanning subgraph of $L(H)$ and $\beta(L(H_0))=\beta(L(H))$. If $X$ consists of the ends of $r\ge3$ disjoint edges of $H$, then $e_H(X)\le4r-5$. Under the degree condition~\eqref{eq3}, this gives
		\begin{equation}\label{eq:matching-edges}
			|D_H(X)|\ge r(d-2)+5 .
		\end{equation}
	\end{lemma}
	\begin{proof}
		Contract each maximal collapsible subgraph $B$ to $v_B$. Replace each edge internal to $B$ by a separate leaf edge at $v_B$. The resulting graph $H$ has the required edge bijection. Incident edges of $H_0$ remain incident in $H$. The added leaf edges preserve reducedness, since a nontrivial collapsible graph has a connected spanning even subgraph and has no bridge.
		
		If $L(H)$ has no $2$-factor, the spanning inclusion gives equality. Otherwise take an admissible partition of $E(H)$ and choose a support for each part. Merge any two parts whose supports meet. The union of two meeting even supports is connected and even, as their edges are disjoint. A star can be merged at its center, either with another star there or with an even support through that vertex. We obtain vertex-disjoint supports, and the largest part has not decreased. Every leaf edge representing an edge of $B$ must now belong to the unique part supported at or through $v_B$.
		
		Lift each even support to $H_0$. At each visited $v_B$, take in $B$ the vertices incident with an odd number of the selected edges leaving $B$. This set is even. Collapsibility gives a connected spanning subgraph of $B$ with precisely this odd set. Together with the edges between the blocks, these subgraphs form a connected even support. It dominates the lifted part, and all its edges belong to that part. A star at a nonsingleton block lifts by taking a connected spanning even subgraph of the block. A star at a singleton remains a star. Thus the merged partition lifts with the same part sizes. By Lemma~\ref{lem2}, $\beta(L(H_0))\ge\beta(L(H))$. The spanning inclusion gives the other inequality.
		
		Every subgraph of a reduced graph is reduced. By Catlin, Han and Lai~\cite{CHL}, in the form of~\cite[Theorem~2.2(i),(iii)]{Lei}, a connected reduced graph $J$ of order at least two with $|E(J)|\ge2|V(J)|-4$ is $K_2$ or $K_{2,t}$. Indeed, $2|V(J)|-|E(J)|-2\le2$ edges suffice to obtain two edge-disjoint spanning trees. Neither graph has three disjoint edges. Thus $H[X]$ has at most $2|X|-5$ edges when connected. When disconnected, each component has order $h\ge2$ and at most $2h-3$ edges by the same result. There are then at most $2|X|-6$ edges in total. Finally sum~\eqref{eq3} over the $r$ disjoint edges and apply~\eqref{eq4}.
	\end{proof}
	
	Suppose that $T$ is a connected positive even subgraph of $H$ on $W$, with $|D_H(W)|=c(L(H))$. For each component $K$ of $H-W$ containing an edge, let $A_K$ be the vertices of $W$ with a neighbor in $K$.
	
	\begin{lemma}\label{lem:attachments}
		Each vertex of $A_K$ has exactly one neighbor in $K$. The set $A_K$ is independent in $H[W]$ and is saturated by a matching in $T$. Let $S$ be a spanning tree of $T$, and let $P$ be a forest on a nonempty set $X\subseteq W$ with edges in $E(H[X])\setminus E(S)$. If $b_K=|A_K\cap X|$, then
		\begin{equation}\label{eq:forest}
			\sum_{K:\,b_K>0}(b_K-1)\le |X|-1-|E(P)|.
		\end{equation}
	\end{lemma}
	\begin{proof}
		Two edges from $a\in W$ to $K$ would give a cycle meeting $T$ only at $a$. Adding it to $T$ would dominate an edge of $K$ as well as all of $D_H(W)$. Now take distinct $a,b\in A_K$ and an $a$--$b$ path through $K$. If $ab\in E(T)$, replace that edge by the path. If $ab\in E(H[W])\setminus E(T)$, add the path and $ab$ to $T$. Both operations give the same contradiction by Lemma~\ref{lem2}.
		
		Each vertex $z$ of $T$ has at most two neighbors in $A_K$ along edges of $T$. Suppose it has three. Each component of $T-z$ sends a positive even number of edges to $z$. We may therefore remove two of the three edges, say $za,zb$, while keeping $T$ connected. Choose them in different components if possible. If all three lead to one component, a fourth edge joins it to $z$. Adding an $a$--$b$ path through $K$ restores even degrees and again increases the number of dominated edges. For $Y\subseteq A_K$, at least $2|Y|$ edges join $Y$ to $N_T(Y)$. Each neighbor receives at most two, and the sets are disjoint by independence. Hall's theorem gives a matching saturating $A_K$.
		
		Add to $P$ one vertex for each $K$ with $b_K>0$ and join it to $A_K\cap X$. Any cycle in this graph uses a component vertex. Replace each such vertex on the cycle by a path through its component. We obtain a cycle in $H$ using no edge of $S$. Its symmetric difference with $T$ contains $S$, has even degrees and connects the new path vertices to $W$. It dominates all of $D_H(W)$ and an edge of a visited component. Thus the auxiliary graph is a forest. Counting its edges proves~\eqref{eq:forest}.
	\end{proof}
	
	The next lemma specifies which edges at a support can be kept when the rest of the line graph is covered by cycles.
	
	\begin{lemma}\label{lem:reserve}
		Let $H$ be simple with $\delta(L(H))\ge d\ge4$. Let $W$ be the vertex set of a connected positive even support or a single star center of degree at least three. For each component $K$ of $H-W$ containing an edge, choose at most $d-3$ edges from $W$ to $K$. There is an admissible partition with a part supported on $W$ containing all chosen edges, all edges of $H[W]$, and all edges from $W$ to isolated vertices of $H-W$. For a star center assume that these prescribed edges number at least three.
	\end{lemma}
	\begin{proof}
		For a fixed $K$, take its internal edges and its unchosen edges to $W$. Replace the end in $W$ of each unchosen edge by a new vertex with four private leaves. Call this graph $J$. Each new edge has line-graph degree at least four. An internal edge of $K$ loses at most $d-3$ neighbors, so it has line-graph degree at least three.
		
		If $\delta(L(J))\ge4$, then $L(J)$ has a $2$-factor~\cite{CP,EO}. Otherwise each edge of line-graph degree three has lost all $d-3$ chosen edges as neighbors. Fix one chosen edge. Every deficient edge shares its end $z$ in $K$. We can take $d_J(z)\ge2$, since if $z$ is a leaf, its unique deficient edge has other end of degree four. Join two copies of $J$ by an edge between the copies of $z$. The new edge has line-graph degree $2d_J(z)\ge4$, and each deficient edge gains a neighbor. The new line graph therefore has a $2$-factor. Its vertex representing the joining edge separates the copies. The cycle through this vertex uses only one copy, so the other copy has a $2$-factor of its own.
		
		Retain the factor cycles of $L(J)$ that meet $E(K)$. None contains a private leaf edge, since the vertex representing its attachment edge separates the private edges from $E(K)$. Restore the original ends in $W$ on these cycles. All their cyclic adjacencies remain. Do this for each $K$. All remaining edges meet $W$ and include the prescribed edges and support. They form the required part.
	\end{proof}
	
	\section{Proof of the main theorem}\label{sec3}
	
	\begin{proposition}\label{prop:circumference}
		Let $G$ be a connected claw-free graph with $\delta(G)\ge d\ge5$. Then
		\[
		\beta(G)\ge
		\begin{cases}
			\min\{c(G)-2,15\},& d=5,\\
			\min\{c(G),20\},& d=6,\\
			\min\{c(G),4d-3\},& d\ge7.
		\end{cases}
		\]
	\end{proposition}
	\begin{proof}
		By Lemmas~\ref{lem1} and~\ref{lem:reduced}, $G$ is a spanning subgraph of $L(H)$ for a reduced graph $H$, with $\beta(G)=\beta(L(H))$. Thus $c'=c(L(H))\ge c(G)$, and $H$ satisfies~\eqref{eq3}. By Lemma~\ref{lem2} a longest cycle of $L(H)$ has a support on $W$. Every edge meeting $W$ can be included, so $|D_H(W)|=c'$. If $W$ is a single star center, it sends at most one edge to each component $K$ of $H-W$ that contains an edge. Two would give a cycle through the center that also dominates an edge of $K$. Lemma~\ref{lem:reserve} then retains all $c'$ edges in one factor component.
		
		Let $T$ be an even support. If $T$ has no matching of size four, Lemma~\ref{lem:attachments} gives at most three edges from $W$ to each $K$. For $d\ge6$, Lemma~\ref{lem:reserve} retains all of them. For $d=5$, let $q$ count the components with three such edges. Retaining two per component when necessary gives a part of size at least $c'-q$. This suffices if $q\le2$. Otherwise, take $X=W$ in~\eqref{eq:forest} and let $P$ consist of one support edge outside a spanning tree. Then $|W|\ge2q+2\ge8$. If $T$ were a cycle, it would contain four disjoint edges. Hence $|E(T)|\ge |W|+1$, by positive even degrees. The support edges and two edges reserved at each of the $q$ components give at least $|W|+1+2q\ge15$ edges in one part.
		
		Now take the ends $X$ of four disjoint edges of $T$. Put $p=e_H(X)\le11$ by Lemma~\ref{lem:reduced}. For each $K$ put $b_K=|A_K\cap X|$. Independence gives $b_K\le4$. Reserve $\min\{b_K,d-3\}$ edges from $X$ to $K$. With $x_+=\max\{x,0\}$, Lemma~\ref{lem:reserve} and~\eqref{eq4} give
		\[
		\beta(G)\ge |D_H(X)|-\sum_K(b_K-d+3)_+
		\ge 4(d+2)-p-\sum_K(b_K-d+3)_+ .
		\]
		For $d\ge7$ there is no loss, and $4(d+2)-11=4d-3$. For $d=5,6$ each loss is at most $(7-d)(b_K-1)_+/3$. The sum of the $(b_K-1)_+$ is at most seven by~\eqref{eq:forest}. If $p\ge10$, at most seven edges of $H[X]$ lie in a spanning tree of $T$. Any three of the remaining edges form a forest, since $H$ is triangle-free. Taking these three for $P$ improves seven to four. Thus, for $p\le9$ and $p\ge10$, respectively, the total losses are at most four and two when $d=5$, and at most two and one when $d=6$. This gives
		\[
		\min\{28-9-4,28-11-2\}=15,\qquad
		\min\{32-9-2,32-11-1\}=20
		\]
		in the two degrees, as required.
	\end{proof}
	
	To prove Theorem~\ref{thm1}, we also need to count the edges outside the support of a longest cycle.
	
	\begin{lemma}\label{lem:outside-order}
		Let $L(H)$ be $2$-connected. Suppose a connected even subgraph on $W$ supports a longest cycle $C$ of $L(H)$, with $c=|D_H(W)|$. Let $K$ be a component of $H-W$ containing an edge, and let $b$ be the number of edges from $K$ to $W$. For nonnegative integers $a,t$ with $a+t\ge\lfloor c/2\rfloor-1$,
		\[
		|E(K)|\le (2^a-1)+(b-1)(2^t-1).
		\]
	\end{lemma}
	\begin{proof}
		The $b$ boundary edges correspond to vertices of $C$, which we call the ports of $K$. There are at least two, since a single port would separate $L(K)$ from the support. Keep one port $s$. To $L(K)$ add $s$, a vertex $z$, and the edge $sz$. Join $s$ to its old neighbors and $z$ to the neighbors in $L(K)$ of all other ports. The resulting graph is $2$-connected. Indeed, $L(K)$ is connected and every port has a neighbor there. After deleting a vertex $x$ of $L(K)$, each component of $L(K)-x$ still has a neighbor among the ports, by $2$-connectivity of $L(H)$. Thus each reaches $sz$.
		
		Take an $st$-numbering with $s$ first and $z$ last~\cite{ET}. Orient the edges in increasing order and take the transitive reduction. Every internal vertex still lies on a directed $s$--$z$ path. The out-neighbors of any vertex in the reduction are incomparable by reachability, as are its in-neighbors. In particular, no two in either set are adjacent in the original graph. Claw-freeness of $L(K)$ gives at most two internal successors and two internal predecessors at an internal vertex. The neighbors of a single port in $L(K)$ form a clique. Hence $s$ has at most one internal successor and $z$ at most $b-1$ internal predecessors.
		
		Replace $z$ on such a path by the original port at its last edge. This gives a path between two distinct vertices of $C$, internally disjoint from $C$. Its length is at most $\lfloor c/2\rfloor$, since together with the longer arc of $C$ it gives another cycle. Each internal vertex is therefore within $a$ forward steps of $s$ or $t$ backward steps of $z$. Otherwise the path has at least $a+t+2>\lfloor c/2\rfloor$ edges. The two searches reach at most $2^a-1$ and $(b-1)(2^t-1)$ internal vertices, respectively. Their union contains $V(L(K))$.
	\end{proof}
	
	\begin{proof}[Proof of Theorem~\ref{thm1}]
		Suppose $\beta(G)<\min\{n,3d+2\}$. Then $G$ is non-Hamiltonian, and~\eqref{eq2} gives $n\ge4d+1$ and $c(G)\ge3d+2$. For $d=6$, Proposition~\ref{prop:circumference} gives $\beta(G)\ge20=3d+2$. For $d\ge7$ it gives $\beta(G)\ge3d+2$, since $4d-3\ge3d+2$. If $d=3$, then $\beta(G)\le10$ and Proposition~\ref{prop:three-small} gives $n\le60$, contrary to $n\ge429$.
		
		It remains to treat $4\le d\le5$. Put $k=d-3$ and $M=3d+1=10+3k$, so $\beta(G)\le M$. Take $L(H)=\operatorname{cl}(G)$ and delete isolated vertices of $H$. By Lemma~\ref{lem1}, $\beta(L(H))=\beta(G)$ and $c(L(H))=c(G)=c\ge M+1$. A longest cycle supported by a star can be retained in a $2$-factor by Lemma~\ref{lem:reserve}, as in Proposition~\ref{prop:circumference}, since $k\ge1$. We may therefore take a connected positive even support on $W$, where $u=|W|$ and $c=|D_H(W)|$.
		
		Let $K_1,\ldots,K_q$ be the components of $H-W$ containing an edge, and let $b_j$ be the number of edges from $K_j$ to $W$. We have $q\ge1$, since otherwise $D_H(W)$ itself gives a factor. Each $b_j\ge2$ by $2$-connectivity. By Lemma~\ref{lem:attachments}, $b_j\le\lfloor u/2\rfloor$. Taking $X=W$ and one support edge outside a spanning tree for $P$ gives $L=\sum_j(b_j-1)\le u-2$. Reserve $k\le2$ edges at each $K_j$. The resulting part has at least $u+kq$ edges and loses at most $\sum_j(b_j-k)$ of the $c$ edges. Hence
		\begin{equation}\label{eq:finite-caps}
			q\le L,\quad u\le M-kq,\quad
			L\le\min\{u-2,q(\lfloor u/2\rfloor-1)\},\quad
			c\le M+L-(k-1)q .
		\end{equation}
		Since $n=c+\sum_j|E(K_j)|$, Lemma~\ref{lem:outside-order} gives
		\begin{equation}\label{eq:finite-order}
			n\le c+q(2^a-1)+L(2^t-1)
			\quad\text{if }a+t\ge\lfloor c/2\rfloor-1 .
		\end{equation}
		
		It suffices to bound $n$ for the two possible values of $k$ together. From~\eqref{eq:finite-caps} we have $u\le10+k(3-q)$ and $c\le10+k(3-q)+q+L$. If $q=2$, then $u\le12$, $L\le10$ and $c\le24$. Taking $(a,t)=(7,4)$ in~\eqref{eq:finite-order} gives
		\[
		n\le24+2(2^7-1)+10(2^4-1)=428.
		\]
		For $q=1$, we have $u\le14$, $L\le\lfloor u/2\rfloor-1\le6$ and $c\le21$. For $q\ge3$, the inequality $k\ge1$ gives $u\le13-q$. Hence $q\le L\le11-q$, so $q\le5$, $L\le8$ and $c\le13+L\le21$. Thus for every $q\ne2$ we can take $(a,t)=(5,4)$ in~\eqref{eq:finite-order}. This gives
		\[
		n\le21+5(2^5-1)+8(2^4-1)=296.
		\]
		Both estimates contradict $n\ge429$.
	\end{proof}
	
	\section{Examples and sharpness}\label{sec4}
	
	The following construction gives examples both in and outside $\mathcal F$. Take disjoint cliques $A_i$ of orders $a_i\ge4$, $1\le i\le3$, and choose distinct $u_i,v_i\in V(A_i)$. Join $v_1,v_2,v_3$ in a triangle. Add a set $Z$ of $s\ge0$ new vertices and make $U=\{u_1,u_2,u_3\}\cup Z$ a clique. Add no further edges. Denote this graph by $S(a_1,a_2,a_3;s)$.
	
	\begin{proposition}\label{prop1}
		Let $S=S(a_1,a_2,a_3;s)$, $n=a_1+a_2+a_3+s$ and $m=\min_i(a_i-2)$. Then $S$ is $2$-connected and claw-free, and
		\[
		c(S)=n-m,\qquad \beta(S)=n-\max\{m,3\}.
		\]
		Its minimum degree is $m+1$ if $s=0$ and $\min\{m+1,s+2\}$ if $s\ge1$. Moreover, $S\in\mathcal F$ if and only if $s=0$.
	\end{proposition}
	\begin{proof}
		Let $X_i=V(A_i)\setminus\{u_i,v_i\}$. A vertex of $X_i$ has degree $a_i-1$. The degrees of $v_i$ and $u_i$ are $a_i+1$ and $a_i+s+1$, respectively, and each vertex in $Z$ has degree $s+2$. This gives the minimum degree. Every neighborhood is covered by at most two cliques. After deletion of any one vertex, either the triangle on the $u_i$ or the triangle on the $v_i$ still joins all three cliques. Every surviving vertex of $Z$ remains adjacent to a surviving $u_i$. Thus $S$ is claw-free and $2$-connected.
		
		A cycle meeting all three $X_i$ would have to traverse each $A_i$ from one of $u_i,v_i$ to the other, since these are its only attachments. The edges of the cycle within the triangle on the $v_i$ would then give degree one at all three vertices. This is impossible. Thus $c(S)\le n-m$. In particular $S$ is non-Hamiltonian. A longest cycle in a $2$-factor must leave at least three vertices for another cycle, so $\beta(S)\le n-\max\{m,3\}$.
		
		Choose $i$ with $|X_i|=m$, and let $j,k$ be the other indices. Take a Hamilton path from $u_j$ to $v_j$ in $A_j$ and one from $v_k$ to $u_k$ in $A_k$. Join them by $v_jv_iv_k$ and by a Hamilton path from $u_k$ to $u_j$ in $U$. This cycle misses exactly $X_i$. For $m\ge3$, a cycle spanning $X_i$ completes a $2$-factor. For $m=2$, replace $v_jv_iv_k$ by $v_jv_k$. The three remaining vertices $X_i\cup\{v_i\}$ form a triangle.
		
		For $s=0$ we have $S=T(a_1,a_2,a_3)$. For $s\ge1$, suppose $S$ were a spanning subgraph of $T(b_1,b_2,b_3)$. Every clique of order at least four in the latter graph lies in one of its three original cliques. Indeed, ordinary vertices have no neighbor outside their own clique, and no four of the six ports form a clique. Each of $A_1,A_2,A_3,U$ has order at least four. Since $U$ meets each $A_i$, all four cliques would lie in the same original clique. They cover $V(S)$, a contradiction.
	\end{proof}
	
	For $d\ge8$ let $G_d=S(d+1,d+1,2d-7;0)$. Then $G_d\in\mathcal F$, $|V(G_d)|=4d-5$, $\delta(G_d)=d$ and $\beta(G_d)=c(G_d)=3d-4$. Thus even the bound $3d$ can fail in $\mathcal F$.
	
	For every $d\ge3$ let $J_d=S(d+1,d+1,d+1;d-2)$. Then $J_d\notin\mathcal F$, $|V(J_d)|=4d+1$, $\delta(J_d)=d$ and $c(J_d)=3d+2$. Proposition~\ref{prop1} gives $\beta(J_3)=10$ and $\beta(J_d)=3d+2$ for $d\ge4$. For every $d\ge107$ these graphs satisfy the order hypothesis of Theorem~\ref{thm1} and attain its bound with $3d+2<|V(J_d)|$. Thus both the coefficient of $d$ and the additive constant in the length bound are best possible.
	
	For graphs outside $\mathcal F$ of arbitrary order,~\eqref{eq2}, Proposition~\ref{prop:circumference} and Theorems~\ref{thm2} and~\ref{thm3} give $\beta(G)\ge\min\{n,\max\{2d+4,3d\}\}$. Indeed a non-Hamiltonian graph outside $\mathcal F$ has $n\ge4d+1$ and $c(G)\ge3d+2$. For $d\ge6$ Proposition~\ref{prop:circumference} already gives $3d+2$ at every order. At $d=3$ the example $J_3$ attains ten. At $d=4,5$ the best guarantees before truncation at $n$ lie in $[12,14]$ and $[15,17]$, respectively. For a bound of the form $\min\{n,\max\{2d+4,3d+a\}\}$ valid at every order and every $d\ge3$ outside $\mathcal F$, the largest possible integer $a$ is therefore at least zero and at most one.
	
	We finish with the question of \v{C}ada and Chiba for the full class of $2$-connected claw-free graphs. A non-Hamiltonian graph in this class has $n>2d+4$ by Matthews and Sumner~\cite{MS}. For $4\le d\le6$, Theorem~\ref{thm2} gives $\beta(G)\ge2d+4$. Taking $T(d+1,d+1,d+1)$ in Proposition~\ref{prop1} gives equality. Together with~\eqref{eq1}, this proves $f(2,d)=2d+4$ for every $d\ge4$.
	
	For $d=3$, Theorem~\ref{thm3} gives $\beta(G)\ge10$ whenever $n\ge13$. Suppose $G$ is non-Hamiltonian and $n\le12$. By~\eqref{eq2}, $G$ is a spanning subgraph of some $T(a_1,a_2,a_3)$. Each clique $A_i$ contains a vertex different from $u_i,v_i$. Its three or more neighbors lie in $A_i$, so $a_i\ge4$. Hence $n=12$ and all three cliques have order four. Denote the two other vertices of $A_i$ by $x_i,y_i$. Both must retain all three neighbors in $G$. Each of $u_i,v_i$ has a neighbor outside $A_i$, since deleting the other vertex would otherwise disconnect $G$. Thus the three $u_i$ induce a triangle or a path. If they form a path with middle vertex $u_i$, then its two ends and $x_i$ are the leaves of an induced claw centered at $u_i$. Hence the $u_i$ form a triangle, and so do the $v_i$. The cycle
	\[
	u_1x_1y_1v_1v_2y_2x_2u_2u_3u_1
	\]
	leaves the triangle $v_3x_3y_3v_3$. This gives $\beta(G)\ge9$. A non-Hamiltonian graph of order twelve has $\beta(G)\le9$, and $T(4,4,4)$ is such a graph by Proposition~\ref{prop1}. Therefore $f(2,3)=9$.
	
	\appendix
	\section{Spanning even subgraphs and the root graph}\label{sec5}
	
	The auxiliary graphs in the appendices may have parallel edges and loops. A loop counts twice towards the degree. A \emph{bond} is an inclusion-minimal edge cut. In a connected graph both sides of a bond are connected. We call internally disjoint paths with common ends \emph{arms}.
	
	\begin{lemma}\label{lem5}
		Let $B$ be a connected bridgeless multigraph of minimum degree at least three.
		\begin{enumerate}[label=\textup{(\roman*)},itemsep=0pt,topsep=3pt]
			\item Some spanning positive even subgraph meets every bond of size three or four.
			\item For any nonnegative edge weights, some spanning positive even subgraph $F$ meets every three-edge bond and satisfies $w(F)\ge\frac23\sum_{e\in E(B)}w(e)$.
		\end{enumerate}
		The two subgraphs may be different.
	\end{lemma}
	\begin{proof}
		If $B$ has one vertex, take all its loops. Otherwise replace a vertex $v$ of degree $r\ge4$ by a path on $r-2$ vertices. Attach two old edge ends to each end of the path and one to each internal vertex. To keep the graph bridgeless, take two edges from $v$ to the same component of $B-v$ and attach them at opposite ends. Such a pair exists since $B$ is bridgeless. These edges and a path in that component put every new path edge on a cycle. There is now one free position at each new vertex. Attach the remaining ends there. The ends of every old loop go to distinct vertices and so still lie on a cycle. Any old cycle using $v$ also lifts through the path. Repetition gives a connected bridgeless cubic multigraph $B'$ without loops. An unchanged cubic vertex cannot have a loop, since its other edge would be a bridge.
		
		Each original vertex $v$ now corresponds to a tree $T_v$. In a $2$-factor of $B'$, if $h$ edges used are internal to a tree of order $s$, the old edges give degree $2s-2h\ge2$ after contraction. They therefore project to a spanning positive even subgraph of $B$. The connected sides of a bond of $B$ lift to connected unions of the trees. Hence the bond lifts to a bond of the same size consisting of old edges.
		
		For (i), use the $2$-factor of $B'$ meeting every bond of size three or four given by Kaiser and \v{S}krekovski~\cite[Corollary~4.5]{KS}. For (ii), give new tree edges weight zero. By Boyd, Iwata and Takazawa~\cite[Section~3]{BIT}, $(2/3)\mathbf1_{E(B')}$ is a convex combination of incidence vectors of $2$-factors. Each factor meets a three-edge bond in zero or two edges, and the mean is two. Every factor in the combination with positive coefficient therefore meets every such bond. Some factor has weight at least $2w(E(B))/3$. Its projection retains this weight.
	\end{proof}
	
	Fix $d\ge3$. In the appendices $H$ is connected, simple and triangle-free. Its line graph is non-Hamiltonian, every bridge of $H$ is a leaf edge, and
	\begin{equation}\label{eq9}
		d_H(x)+d_H(y)\ge d+2\qquad(xy\in E(H)).
	\end{equation}
	The root of the closure of a non-Hamiltonian $2$-connected claw-free graph of minimum degree at least $d$ has these properties after isolated vertices are deleted. Indeed, a nonleaf bridge would give a cut vertex in the line graph.
	
	Delete all leaves of $H$ to obtain its \emph{core} $R$. The star case has a Hamiltonian line graph. Otherwise $R$ is connected and bridgeless, and a vertex of degree one in $R$ would give a nonleaf bridge in $H$. If $R$ is a cycle, it dominates every edge of $H$, again giving a Hamiltonian line graph. Suppress all vertices of degree two in $R$ to obtain the \emph{skeleton} $B$. This is a connected bridgeless multigraph of minimum degree at least three. Its vertices are the \emph{branch vertices}. If $B$ has just one vertex, the core is a union of cycles meeting there, and is itself a dominating even subgraph. Hence $|V(B)|\ge2$.
	
	Each edge $e$ of $B$ represents a path $P_e$ in $R$, or a cycle from a branch vertex to itself for a loop. Each internal vertex has core degree two. It has \emph{type $A$} if it carries a leaf edge and \emph{type $Z$} otherwise. By~\eqref{eq9}, a type-$A$ vertex has at least $d-1$ leaf edges. No two type-$Z$ vertices are adjacent. Give $e$ weight
	\[
	w(e)=|E(P_e)|+\text{the number of leaf edges at internal vertices of }P_e .
	\]
	We also use $w(P_e)=w(e)$. A \emph{light} path is a direct edge of weight one or a two-edge path through a type-$Z$ vertex of weight two. Every other path is \emph{heavy} and has weight at least $d+1$. If $p_0$ is the number of leaves at branch vertices, then
	\begin{equation}\label{eq10}
		w(E(B))+p_0=|E(H)|.
	\end{equation}
	
	Prescribe either all three-edge bonds or all bonds of sizes three and four. Choose a spanning positive even subgraph $F$ of maximum weight among those meeting every prescribed bond. We call its edges and their paths \emph{selected}. The paths of a component of $F$ form its \emph{expanded support}. For such a support an unselected path is \emph{internal} if both ends lie there and a \emph{boundary path} if exactly one end lies there. Contract the components of $F$ and delete loops to obtain $Q$.
	
	\begin{lemma}\label{lem6}
		The unselected edges of $B$ form a forest. An unselected edge parallel to a selected edge has no greater weight. The graph $Q$ is connected and bridgeless and has no bond of a prescribed size. If $|V(Q)|>1$, then $\delta(Q)\ge2$ and $Q$ has no vertex of degree three. If four-edge bonds are prescribed, every vertex of degree four in $Q$ is a cut vertex. An expanded four- or five-cycle has at most one internal unselected path. Such a path is nondirect and joins nonadjacent cycle vertices.
	\end{lemma}
	\begin{proof}
		Adding an unselected cycle preserves even degrees and every required bond intersection, but increases weight. This excludes unselected loops and parallel pairs as well. We may also replace a component of $F$ by any connected positive even subgraph on the same branch vertices. Every bond splitting those vertices still meets the replacement. Every other bond met by $F$ is met elsewhere. Exchanging parallel edges now gives the weight assertion. In particular, no unselected edge can be parallel to a selected direct edge, since a second direct edge is excluded by simplicity and a longer path has greater weight.
		
		Contraction preserves connectedness and bridgelessness. A bond of $Q$ lifts to a bond of $B$ between unions of whole components of $F$, so it cannot have a prescribed size. If $|V(Q)|>1$, each component of $Q-v$ sends at least two edges to $v$. Thus $\delta(Q)\ge2$, and the incident edges at any non-cut vertex form a bond. This excludes degree three and proves the assertion about degree four.
		
		Let $C$ be an expanded four- or five-cycle. A direct chord gives a triangle. A path between consecutive vertices would be parallel to a selected direct edge. Suppose two internal paths remain. Their ends are different pairs by the forest property. If the pairs are disjoint, name the paths $P_{ac},P_{bd}$ in cyclic order, choosing the names so that $ab,cd\in E(C)$. Replacing $ab,cd$ by the two paths gives a connected spanning even subgraph on the same branch vertices. If they share $a$, then $C$ is a five-cycle and their other ends $c,d$ are adjacent. Replace $cd$ by $P_{ac}$ and $P_{ad}$. In each case the deleted edges have weight one and the new paths have weight at least two. This contradicts maximality.
	\end{proof}
	
	\begin{lemma}\label{lem7}
		An unselected path can give its first edge at either prescribed end to the part there. The other path edges and its internal leaf edges can be assigned to the other end or to stars of at least three edges at internal vertices. If $d\ge4$ and the path is nondirect, both end edges can be given to the endpoint parts.
	\end{lemma}
	\begin{proof}
		Orient the path from the prescribed end and reserve its first edge. Give each internal type-$A$ vertex its leaves and its successor edge. The successor edges are distinct and avoid the reserved edge. Each resulting star has at least three edges. Give each remaining edge incident with a type-$A$ vertex to one such star. By independence of the type-$Z$ vertices, any edge still to assign is at the other branch end. This also covers the light paths. If $d\ge4$, the leaves alone at a type-$A$ vertex already form a star of size at least three. On a nondirect path reserve both end edges and assign each remaining edge to a type-$A$ end.
	\end{proof}
	
	For a component of a spanning positive even subgraph of $B$ on $U$, let $W_U$ be the weight of its selected edges plus the number of leaf edges at its branch vertices. Let $i_U$ be the number of internal unselected paths and $b_U=|\partial_B U|$. The component can keep all $W_U$ edges and one end edge of each unselected path meeting $U$, by Lemma~\ref{lem7}. Each other support still has at least four edges by triangle-freeness. Hence
	\begin{equation}\label{eq:component-counts}
		\beta(L(H))\ge W_U+i_U+b_U\ge |D_B(U)|,\qquad \sum_U W_U=w(F)+p_0 .
	\end{equation}
	For the weighted choice in Lemma~\ref{lem5}(ii),~\eqref{eq10} gives $\sum_U W_U\ge(2n+p_0)/3$, where $n=|E(H)|$.
	
	\begin{lemma}\label{lem8}
		In each of some expanded supports $S_i$, take a subgraph $T_i$, allowing whole internal unselected paths as well. Join the $T_i$ by a set $\mathcal P$ of whole boundary paths at visited ends so that the union $T$ is connected and positive even. Let $L_i$ consist of the edges of $S_i$ and its leaves, each internal path used by $T_i$ and its leaves, and the designated end edges of any unused internal paths. Suppose $T_i$ dominates $L_i$ and visits both ends of every unused internal nondirect path.
		
		In each $S_i$ suppose at most one unvisited vertex has an edge outside $L_i$. Suppose such a vertex is leafless, has a boundary incidence and has two old support edges outside $T_i$. Let $O$ be the set of these vertices. An $o\in O$ is \emph{forced} if it is joined by a boundary end edge to a type-$Z$ vertex. Let $R\subseteq O$ be inclusion-minimal subject to containing the forced vertices and meeting every direct edge within $O$. Let $X$ be any set of distinct end edges of unused boundary paths at vertices visited by $T$. For $d=3$, assume $X\cup\bigcup_i L_i$ prescribes at most one end edge on each unused nondirect path. There is an admissible partition retaining the unchosen supports, with a part $M$ supported by $T$ such that
		\begin{equation}\label{eq11}
			|M|\ge \sum_i|L_i|-2|R|+\sum_{P\in\mathcal P}w(P)+|X| .
		\end{equation}
	\end{lemma}
	\begin{proof}
		Give each $o\in R$ its two omitted support edges. These pairs are disjoint, since there is at most one such vertex per support. Give each forced vertex its edges to boundary vertices of type $Z$. By minimality of $R$, each nonforced $o\in R$ has a direct neighbor in $O\setminus R$. Give one such edge to $o$, then assign any other direct edges within $O$ to ends in $R$. Each $o\in R$ now has a star of at least three edges.
		
		Give $M$ the remaining local edges, the used boundary paths and their internal leaves, and $X$. Each unchosen support takes its own edges and leaves. On the unused nondirect paths apply the assignment in Lemma~\ref{lem7}, orienting from the prescribed end if $d=3$. The successor of a type-$A$ vertex cannot be an edge reserved at a forced vertex, since the internal end of a reserved edge there has type $Z$. After forming the internal stars, every remaining edge has a branch end. An edge from an unvisited vertex to type $Z$, or between two unvisited vertices, has already been assigned. All other remaining edges can be given to a part at a visited end. The only edges subtracted from the stated count for $M$ were the two support edges at each vertex of $R$.
	\end{proof}
	
	\section{Minimum degrees four to six}\label{sec6}
	
	\begin{theorem}\label{thm2}
		Let $d\in\{4,5,6\}$. Every $2$-connected claw-free graph $G$ of order $n$ with $\delta(G)\ge d$ satisfies $\beta(G)\ge\min\{n,2d+4\}$.
	\end{theorem}
	
	For $d=6$, Proposition~\ref{prop:circumference} gives $\beta(G)\ge\min\{c(G),20\}$. The bound $c(G)\ge\min\{n,16\}$ of Matthews and Sumner~\cite{MS} proves the assertion.
	
	Let $d\in\{4,5\}$ and suppose $G$ is a counterexample. Then $G$ is non-Hamiltonian and $\beta(G)\le2d+3$. Take the reduced root $H$ from Lemmas~\ref{lem1} and~\ref{lem:reduced}. Its line graph contains $G$ as a spanning subgraph and has the same $\beta$. Thus it is $2$-connected, $H$ has no nonleaf bridge, and~\eqref{eq9} holds. In the skeleton of Appendix~\ref{sec5}, choose $F$ of maximum weight meeting every bond of size three or four.
	
	For an expanded support $S$, let $m=|E(S)|$ and let $P$ count the leaves at $V(S)$. Let $q$ and $p$ count its internal unselected direct and nondirect paths, respectively, and let $b$ count its boundary paths. Put
	\[
	I=m+P+q+2p,\qquad W=I+b=|D_H(V(S))|.
	\]
	The $I$ local edges are the support edges, the leaf edges, the internal direct edges and both end edges of each internal nondirect path. By Lemma~\ref{lem7}, one part can take all $W$ edges. If $S$ contains $r\ge3$ disjoint edges,~\eqref{eq:matching-edges} gives
	\begin{equation}\label{eq:local-matching}
		r(d-2)+5\le W\le2d+3 .
	\end{equation}
	The matching number is therefore at most two for $d=5$ and at most three for $d=4$.
	
	Two specified boundary ends determine vertices $x,y$ of $S$, their \emph{ports}. For $x\ne y$ a trail between them is represented by a connected subgraph with odd-degree set $\{x,y\}$. For $x=y$ we may use $S$. We call a trail \emph{full} if it dominates the $I$ local edges and visits every leaf center, boundary end and internal nondirect path end on $S$. Any unselected path used by a trail is taken in full. A cycle is \emph{plain} if $p=q=0$.
	
	\begin{lemma}\label{lem:low-trails}
		Suppose $b\ge2$. Except on a plain four- or five-cycle, $I\ge6$ and every pair of boundary ends admits a full trail. If $b=2$, every support has $I\ge d+2$. Its two ends admit a full trail that visits every original branch vertex and leaf center on $S$ and omits at most four support edges. These conclusions still hold after setting aside one internal nondirect path and counting its ends as two boundary ends.
		
		On a plain four- or five-cycle, coincident or adjacent ports admit a spanning trail. Otherwise a trail dominating the local edges omits one leafless vertex. Let $r$ count the boundary ends at the omitted vertex, with $r=0$ if none is omitted. The number of unused ends at visited vertices is $E=b-2-r$. For a plain four-cycle, $2d-4\le D=b+P\le2d-1$ and $r\le\lfloor(D-2)/2\rfloor$. For a plain five-cycle, $P=0$, $b\ge2d-4$ and $E\ge2d-6$.
	\end{lemma}
	\begin{proof}
		Setting aside a path replaces $(p,b)$ by $(p-1,b+2)$ and changes neither $W$ nor any degree. Coincident ports use $S$. Adjacent ports on a cycle use the cycle with the edge between them deleted.
		
		First suppose $S$ is a cycle. Let $s=d-2$ and $t_v=d_H(v)-2$ on $S$. Then
		\[
		t_u+t_v\ge s\quad(uv\in E(S)),\qquad
		D=\sum_{v\in V(S)}t_v=2q+2p+b+P,\qquad W=m+D-q .
		\]
		Since $D\ge sm/2$ and $2q\le D-2$, we have $W\ge1+(s+4)m/4$. Hence $m\le6$ when $d=4$. For $d=5$,~\eqref{eq:local-matching} gives $m\le5$.
		
		For $m=4,5$, Lemma~\ref{lem6} gives $q=0$ and $p\le1$. On a four-cycle, $2s\le D\le2s+3$. On a plain four-cycle with opposite ports, omit the intervening vertex with smaller $t_v$. Each port has positive increment, so the smaller value is at most $\lfloor(D-2)/2\rfloor\le s$. A leaf center has increment at least $s+1$ by~\eqref{eq9}. Thus the omitted vertex is leafless and its increment is just $r$. If $b=2$, then $r=0$ and it is not a branch vertex. For every four-cycle with $b=2$, $I=4+D-2\ge2s+2\ge d+2$.
		
		On a five-cycle, $\lceil5s/2\rceil\le D\le2s+2$. Two disjoint cycle edges avoid each vertex $v$, so $t_v\le D-2s\le2$. There are no leaves. Also $b=2$ is impossible, since it would give $D=b+2p\le4$. On a plain five-cycle $b=D\ge2s$. For nonadjacent ports use their longer arc. At most two boundary ends lie at the omitted vertex, so $E\ge b-4$. This gives $E\ge2s-2$ except possibly for $s=2$, $b=5$. In that case all five adjacent inequalities are equalities, every increment is one and $E\ge2$. The same bound holds for coincident or adjacent ports, where $E=b-2$.
		
		If either short cycle has an internal path $P_{ac}$, label the cycle $abcda$ or $abcdea$. The path joins nonadjacent vertices by Lemma~\ref{lem6}. For ports $a,c$ use $S\cup P_{ac}$. The other opposite pair on the square uses $b-a-P_{ac}-c-d$. On the pentagon the remaining nonadjacent pairs reduce by reflection to $b,d$ and $a,d$. They use $b-c-P_{ca}-a-e-d$ and $(S\cup P_{ac})-cd$, respectively. All these trails visit every cycle vertex and $I\ge m+2$.
		
		A six-cycle requires $d=4$. It has at most one direct chord, since its six vertices span at most seven edges by Lemma~\ref{lem:reduced}. Now $D\ge6$ and $6+D-q\le11$ imply $q=1$ and $D=6$. Adjacent increments sum to two. The chord joins opposite vertices, so each parity class has a positive increment. Hence every increment is one. Label the cycle $abcdefa$ with chord $ad$. There are no leaves and $(p,b)$ is $(0,4)$ or $(1,2)$. Thus $I\ge7$. Opposite ports, say $b,e$, use $b-c-d-a-f-e$. Up to symmetry the remaining nonadjacent pair is $c,e$. If $p=0$, use $c-b-a-f-e$. The omitted vertex $d$ has no external incidence. If $p=1$, the internal path joins $b,f$ and we use $c-b-P_{bf}-f-a-d-e$. In the two-end case the trail spans the six vertices and omits at most three support edges.
		
		Now suppose $S$ is not a cycle and has matching number at most two. Every cycle has length four or five. An edge leaving a five-cycle would extend a matching on the other four cycle vertices, and a spanning five-cycle has no chord. Take a four-cycle instead. No edge is disjoint from it. Each vertex outside the cycle has even positive degree in $S$ and is adjacent to an opposite pair on the cycle. If two such vertices use different pairs, one edge from each, together with a cycle edge, gives a matching of size three. Thus $S=K_{2,2j}$, and $8\le m\le2d+1\le11$ gives $S=K_{2,4}$.
		
		Let $a,b'$ be the two high vertices. No direct edge can be added, by triangle-freeness. For ports $a,x$ with $x$ low, use $S-ax$. For low ports $x,y$ use $S-\{ax,ay\}$. For ports $a,b'$, an internal path joins either $a,b'$ or two low vertices $x,y$, by the parallel-edge assertion in Lemma~\ref{lem6}. Use $S\cup P_{ab'}$ or $(S\cup P_{xy})-\{ax,b'y\}$, respectively. If there is no internal path, $P+b\le2d-5$. The two high ports each use one increment. A low leaf center would need another $d-1$, and a boundary end at every low vertex would need another four. Neither is possible. Omit the arm through a low vertex with no boundary end. The other three arms give a trail that dominates the omitted edges and visits every branch vertex and leaf center.
		
		Finally suppose $S$ has three disjoint edges. Then $d=4$ and $8\le m\le9$. Decompose $S$ into two edge-disjoint cycles. Their lengths are four and four, or four and five. Their common vertices are independent on both cycles, since an edge of one and a path of length at most two on the other would repeat an edge or form a triangle. Thus they have one or two common vertices. Two four-cycles with two common vertices give $K_{2,4}$.
		
		For $m=9$ there are just two boundary ends and no other additions, since $W\le11$. If the cycles share only one vertex, their private paths contain three disjoint edges whose ends have support degree two. Each needs two increments, but only two are available in total. If the cycles share two vertices, their four arms have lengths $2,2,2,3$. The middle edge $xy$ of the long arm needs both increments. For distinct ports use $S-xy$, and for coincident ports use $S$.
		
		For two four-cycles $vxayv$ and $vub'zv$ with only $v$ in common, each private three-vertex path needs at least two increments. At most $3+q\le4$ are available, since $W\le11$ and $b\ge2$. Equality forces two increments at each middle vertex $a,b'$, the direct edge $ab'$ and one boundary end at each of $a,b'$. The path $a-x-v-u-b'$ suffices. The two omitted vertices are leafless and have core degree two. This trail omits four support edges. In every noncycle case $I\ge8$, which completes the proof.
	\end{proof}
	
	\begin{proof}[Completion of the proof of Theorem~\ref{thm2}]
		Suppose first that $F$ is connected. Some unselected path $P_*$ is heavy. Otherwise the expanded support visits all branch vertices and leaf centers, and the remaining core vertices are independent vertices of type $Z$. It would dominate $H$. The ends of $P_*$ are distinct by Lemma~\ref{lem6}. Set it aside and apply Lemma~\ref{lem:low-trails} with its ends as the two boundary ends. The trail between them visits all original branch vertices and leaf centers on the support and omits at most four support edges. Adding $P_*$ makes it connected and even. It uses whole skeleton paths, since their internal vertices have core degree two. Its projection to $B$ is connected, spanning and even, so it meets every bond. Every selected path with an internal leaf center is retained, since even degree there requires both path edges. The new weight is at least $w(F)-4+w(P_*)>w(F)$, a contradiction.
		
		Thus $Q$ has at least two vertices. Choose a cycle of $Q$ through $k$ components, allowing a parallel pair for $k=2$. Join their trails along the chosen boundary paths. The union is connected and even. At each component $i$, take as $L_i$ its $I_i$ local edges and the other edges and leaves of any internal path used by the trail. A full trail visits every external incidence. Only a plain cycle can have an omitted vertex with an external incidence, and both its support edges are available for a star. Let $E_i$ count the unused boundary ends at visited vertices. Keep the first edge at each such end. Each edge is counted at most twice, so Lemma~\ref{lem8} gives
		\begin{equation}\label{eq:join-low}
			|M|\ge \sum_{i=1}^k(I_i+E_i/2)+k-2|R| .
		\end{equation}
		
		Put $A=(d+5)/2$. We claim that $I+E/2\ge A$ at each component, with a further $1/2$ if the omitted vertex is forced. A nonplain support, including a noncycle, gives $I\ge6$. A plain five-cycle gives at least $5+(2d-6)/2=d+2$. For a plain four-cycle the sum is $3+(D+P-r)/2$. If $r>0$, then $D-r\ge(D+2)/2\ge d-1$ by Lemma~\ref{lem:low-trails}. The same lower bound holds if $r=0$. If the omitted vertex is forced, its neighbor of type $Z$ gives $r\ge d-2$ by~\eqref{eq9}. The smaller-increment choice gives $D\ge2r+2$, so now $D-r\ge d$.
		
		For $k\ge3$ and $|R|<k$,~\eqref{eq:join-low} gives $|M|\ge k(A-1)+2\ge2d+4$. If $|R|=k$, every component has an omitted vertex in $R$ and all are forced. Otherwise removing a nonforced vertex would still cover every direct edge between omitted vertices, contrary to minimality. The extra $1/2$ at each component gives $|M|\ge\lceil k(A-1/2)\rceil\ge2d+4$ for $d=4,5$.
		
		It remains that the underlying simple graph of $Q$ is a tree. Take a leaf $U$ with neighbor $V$. The $t=b_U$ parallel edges between them form a bond, so $t=2$ or $t\ge5$.
		
		If $t=2$, the trail at $U$ is full and $I_U\ge d+2$. At $V$ the $E_V$ unused visited ends give distinct edges. Its possible omitted vertex needs a star only if forced. Let $f=1$ in that case and $f=0$ otherwise. Then $|M|\ge I_U+(I_V+2+E_V-2f)$. The second term is at least $d+2$. Indeed, a nonplain part has $I_V\ge6$ and $f=0$. A plain five-cycle gives at least $5+2+(2d-6)-2=2d-1$. A plain four-cycle gives $4+D-r-2f$, and the bounds above give $D-r\ge d-1$ if $f=0$ and $D-r\ge d$ if $f=1$.
		
		Suppose $t\ge5$. Unless both supports are plain five-cycles, two connecting paths can be chosen with full trails on both sides. A nonplain support accepts any pair. Among three ports on a four- or five-cycle two coincide or are adjacent. If both supports are plain and one is a four-cycle, two of five paths start at the same four-cycle vertex $x$. If their other ends $y,z$ are distinct and nonadjacent, every vertex of the other cycle equals or is adjacent to at least one of $y,z$. Hence, unless a suitable pair already exists, all remaining paths must start opposite $x$. Among three of their other ends two coincide or are adjacent, giving the required pair.
		
		With full trails at both ends, keep one end edge of each of the $b_V-2$ unused paths at $V$. Then $|M|\ge I_U+I_V+b_V$. For a plain cycle $I+b\ge2d$, and every part has $I\ge4$. Since $b_V\ge b_U$, this suffices whenever one part is plain. Otherwise $I_U,I_V\ge6$ and $b_V\ge5$. For two plain five-cycles choose coincident or adjacent ports at $U$, keeping the first edge of each of its $t-2$ unused paths. At most one star is needed at $V$. Now $|M|\ge10+2+(t-2)-2=8+t$, and $t=b_U\ge2d-4$ by Lemma~\ref{lem:low-trails}. This again gives $|M|\ge2d+4$.
	\end{proof}
	
	\section{A factor component of length at least ten}\label{sec8}
	
	\begin{theorem}\label{thm3}
		Every $2$-connected claw-free graph $G$ of order $n\ge13$ with $\delta(G)\ge3$ has a $2$-factor containing a cycle of length at least ten.
	\end{theorem}
	\begin{proof}
		Suppose $\beta(G)\le9$. Use the root and skeleton of Appendix~\ref{sec5} with $d=3$, and maximize $w(F)$ over the spanning positive even subgraphs meeting all three-edge bonds. For one component put $W=W_U$, $i=i_U$ and $b=b_U$. Lemma~\ref{lem5}(ii) and~\eqref{eq:component-counts} give
		\[
		W+i+b\le9,\qquad \sum_U W_U\ge\left\lceil(2n+p_0)/3\right\rceil\ge9 .
		\]
		If $F$ is connected, at least one skeleton edge is unselected, since the whole core dominates $H$. Then $W+i\ge10$. Thus each component is proper and $b\ge2$. Its expanded support is a cycle, since a noncycle contains at least two edge-disjoint cycles and so has at least eight edges. We have $W\ge4$, whence $b\in\{2,4,5\}$ by Lemma~\ref{lem6}. Also $i\le1$, since $i\ge2$ would leave a support of length at most five with two internal unselected paths.
		
		Fix two boundary ends on a support. We construct a trail between their ports that dominates the cycle and its leaves, and visits the ends of every unused internal path. It misses at most one branch vertex. When it misses one, $b\ge4$, that vertex is leafless with one boundary incidence, and a visited vertex has an unused boundary incidence.
		
		Coincident ports use the cycle itself. For distinct ports let $r$ be the number of branch vertices on the cycle. Each is incident with an unselected edge, so $2\le r\le2i+b$. When $r=2$, the ports are these two vertices. At most one internal vertex of the cycle carries leaves, since two such vertices would give $W\ge8$. Use the arc containing it, or either arc if there is none. The unused arc has at most one internal vertex, since all its internal vertices have type $Z$. Its edges are dominated.
		
		Suppose $i=1$ and $r\ge3$, and let $P$ be the internal unselected path. We have $W\le6$ and $r\le4$. Indeed, $b=2$ gives $r\le4$, while $b\ge4$ gives $W\le4$. If the ports are the ends of $P$, use the cycle together with $P$. For $r=3$ and any other pair, take the arc through the third branch vertex. The omitted arm is light. A heavy arm would contribute at least four, the distinct selected arm parallel to $P$ at least two by Lemma~\ref{lem6} and simplicity, and the third arm at least one. This exceeds $W\le6$.
		
		For $r=4$, a heavy arm and the other three arms would already have weight at least seven. Thus all four are light. Ports consecutive in the skeleton use the other three arms. For opposite ports, $P$ joins either the ports or the other opposite pair. When $b=2$, the four unselected incidences cover four distinct branch vertices. When $b\ge4$, the cycle consists of four direct edges, and Lemma~\ref{lem6} excludes a parallel addition. If $P$ joins the other opposite pair, use $P$ between two cycle arms to visit all four branch vertices. All unused light arms are dominated at their ends.
		
		For $i=0$ and $r\ge3$ we have $b\ge4$ and $W\le5$. The support is a four-cycle with at most one leaf or a leafless five-cycle. Adjacent ports use the longer arc. For opposite ports on a four-cycle, omit the intervening vertex of smaller increment $d_H(v)-2$. The increments sum to $b+P\le5$, where $P$ counts leaves, and the ports use at least two. The omitted increment is therefore at most one, too small for a leaf center by~\eqref{eq9}. On a five-cycle $b=4$. For nonadjacent ports use the longer arc. If the omitted vertex had two boundary incidences, the two internal vertices of this arc would be adjacent vertices of degree two, contrary to~\eqref{eq9}. In both cases an omitted branch vertex has just one boundary incidence, and $b\ge4$ gives the required unused incidence at a visited vertex.
		
		Join such trails along whole boundary paths to form a connected even subgraph. As local edges in Lemma~\ref{lem8}, take the old cycles and their leaves and all internal paths used, with their leaves. If $h$ branch vertices are missed, the joined part has at least
		\[
		\sum_{U\ {\rm joined}}W_U+\sum_{e\ {\rm used\ between\ parts}}w(e)-2h
		\]
		edges. One unused edge at a visited boundary end increases this count by one. This single choice respects the one-end restriction for $d=3$.
		
		A cycle of $Q$ through $k\ge3$ components gives at least $5k-2h$, with $h\le k$. This is at least ten unless $k=h=3$. In that case any one of the unused incidences at a visited vertex supplies the tenth edge. Hence the underlying simple graph of $Q$ is a tree. Each parallel class is a bond of size two, four or five. A class of size at least four exhausts both its end vertices, since $\Delta(Q)\le5$ and every other class has size at least two. If all classes have size two, $Q$ is a doubled path.
		
		If $Q$ has two vertices, choose two paths whose trail on the first support misses no branch vertex. For $b=2$ this follows from the construction. For $b\ge4$ the cycle has length at most five, so two ports coincide or are adjacent. The other trail misses at most one branch vertex. The two components together have weight at least nine. With no omission we obtain at least $9+2$ edges. With one omission the unused end at a visited vertex gives at least $9+2-2+1=10$.
		
		Otherwise take the first three vertices $A,B,C$ of the doubled path. Join $A,B$ along their two paths $e_1,e_2$. The trail at $A$ visits every branch vertex. Without an omission at $B$ the two weights and the two paths already give ten. An omission at $B$ leaves an unused edge towards $C$. To keep $W_A+W_B+w(e_1)+w(e_2)-2+1$ below ten, we must have $W_A=W_B=4$ and $w(e_1)=w(e_2)=1$. Thus $B$ is a plain leafless four-cycle with opposite ports towards $A$. Each other vertex of the four-cycle must have an incidence towards $C$, since otherwise it could be omitted at no cost. The two ports towards $C$ are therefore opposite as well. A perfect matching of the four-cycle pairs the two ports towards $A$ with the two towards $C$. Use this matching at $B$, the trails at $A,C$ and all four connecting paths. Their union is connected and even. It visits all vertices at $B$ and can miss a branch vertex only at $C$. By Lemma~\ref{lem8} the joined part has at least $3\cdot4+4-2=14$ edges, a contradiction.
	\end{proof}
	
	\section{Bounding the order at minimum degree three}\label{sec:degree-three-finite}
	
	The cubic graph in Lemma~\ref{lem5} can have parallel edges. We need the following extension of the simple-graph result of K\"undgen and Richter. Two parallel edges count as a cycle of length two here.
	
	\begin{lemma}\label{lem:cubic-seven}
		A connected bridgeless loopless cubic multigraph on at least twelve vertices has a $2$-factor with a cycle of length at least seven.
	\end{lemma}
	\begin{proof}
		Suppose every cycle in every $2$-factor has length at most six. Reduce a double edge $xy$ with external neighbors $p,q$ by deleting $x,y$ and adding $pq$. We have $p\ne q$, since the third edge at a common neighbor would be a bridge. The new graph is cubic and bridgeless. In particular, a cycle passing through the pair from outside uses $pq$ after the reduction. Repeat until we reach a simple graph or two vertices joined by three edges.
		
		In reverse, expand $e=pq$ to $px,xy,xy,yq$. A factor using $e$ can pass through $x,y$ and lengthen its cycle by two. A factor omitting $e$ takes the two-cycle on $x,y$. Thus all intermediate graphs inherit the bound of six, and no edge lying on a factor cycle of length at least five can be expanded.
		
		A simple bridgeless cubic graph is $2$-connected, since a cubic cut vertex has an incident bridge. By K\"undgen and Richter~\cite[Theorem~3.1 and Section~1]{KR}, the only possible simple terminal graphs are $K_4$, $K_{3,3}$, the triangular prism and the Petersen graph. Indeed, the Hamiltonian ones must have at most six vertices. Every edge of $K_{3,3}$ or of the prism lies on a Hamilton cycle. In the prism this follows by symmetry from a Hamilton cycle using both kinds of edges. Every Petersen edge lies on a five-cycle of a $2$-factor~\cite[Section~2]{KR}. These three graphs allow no expansion. In $K_4$ any two edges lie on a common Hamilton cycle. After one expansion every edge, including either member of the new pair, lies on a Hamilton six-cycle. Hence this case has at most six vertices.
		
		One expansion of the triple edge gives a four-cycle with two opposite edges doubled. Any two nonparallel edges of this graph lie on a Hamilton cycle. After an edge $e$ is expanded, every edge except possibly its parallel mate lies on a Hamilton six-cycle. If that mate is also expanded, take a six-cycle through either of the two expanded paths and the two-cycle inside the other path. In this way every edge lies on a six-cycle of some $2$-factor. No further expansion is possible, so this case has at most eight vertices. In all cases the order is at most ten.
	\end{proof}
	
	\begin{proposition}\label{prop:three-small}
		If $G$ is $2$-connected and claw-free with $\delta(G)\ge3$ and $\beta(G)\le10$, then $|V(G)|\le60$.
	\end{proposition}
	\begin{proof}
		Put $n=|V(G)|$. The Hamiltonian case gives $n\le10$. Otherwise take $H,B,w,p_0$ as in Appendix~\ref{sec5}, with $d=3$. For a component on $U$ of any spanning positive even subgraph of $B$, let $j$ be the number of selected edges in it and put $i=i_U$, $b=b_U$. Equation~\eqref{eq:component-counts} gives
		\begin{equation}\label{eq:three-cap}
			W_U+i+b\le10,\qquad |D_B(U)|=j+i+b\le10 .
		\end{equation}
		Let $u(U)=\sum_{v\in U}(d_B(v)-2)=2(j-|U|)+2i+b$ and $s=u(V(B))$.
		
		We first prove that $s\le10$ or $|E(B)|\le10$. Suppose $s>10$. The cubic multigraph $B'$ in Lemma~\ref{lem5} has $s$ vertices, since the tree at $v$ has $d_B(v)-2$ vertices. Also $s=2|E(B)|-2|V(B)|$ is even. By Lemma~\ref{lem:cubic-seven}, some $2$-factor of $B'$ has a cycle of length at least seven. When the trees are contracted, the factor projects to a spanning positive even subgraph of $B$. One of its components contains the vertices whose trees cover this cycle, so $u(U)\ge7$ for that component.
		
		Among the spanning positive even subgraphs with such a component choose $F$ of maximum weight, and fix a component on $U$ with $u(U)\ge7$. The exchanges of Lemma~\ref{lem6} still apply. Adding an unselected cycle can only merge components, and $d_B(v)-2>0$ for every $v$. A replacement on the same branch vertices keeps their sum unchanged. In particular the unselected edges form a forest, an unselected parallel edge cannot be heavier than a selected one, and an expanded four- or five-cycle has at most one internal unselected path joining nonadjacent vertices.
		
		If $U=V(B)$, then~\eqref{eq:three-cap} gives $|E(B)|\le10$. Otherwise $b\ge2$. Let $T$ be the expanded support. A noncycle $T$ contains at least two edge-disjoint cycles, each of length at least four. By~\eqref{eq:three-cap} it then consists of two four-cycles, with $|E(T)|=W_U=8$, $i=0$ and $b=2$. The cycles share at most two vertices. On any three common vertices each would use at least two of the three possible edges, contrary to edge-disjointness. Thus $|V(T)|\ge6$. Subdivision preserves the difference between edge and vertex counts, so $j-|U|=8-|V(T)|\le2$ and $u(U)\le6$.
		
		It remains that $T$ is a cycle. Then $u(U)=2i+b$. If $i=0$,~\eqref{eq:three-cap} gives $b\le6$. If $i\ge2$, the short-cycle assertion gives $|E(T)|\ge6$, whence $i+b\le4$. This forces $i=b=2$. Both cases contradict $u(U)\ge7$. For $i=1$,~\eqref{eq:three-cap} and $u(U)\ge7$ force $b=5$ and $W_U=4$. Thus $T$ is a leafless four-cycle $axcya$, with an internal unselected path $P$ between $a,c$. If $P$ is light, take both of its edges and one end edge from each of the five boundary paths. Together with $T$ this gives eleven edges in one part. The internal vertex of $P$ has no leaf, and Lemma~\ref{lem7} completes the partition on the boundary paths.
		
		Hence $P$ is heavy, with $w(P)\ge4$. Both $x$ and $y$ are branch vertices. Otherwise the two-edge arm through a nonbranch vertex is a selected skeleton edge of weight two parallel to $P$, contrary to the weight choice. Thus $U=\{a,x,c,y\}$ induces a diamond in $B$. The diamond is collapsible. Contracting one of its triangles gives a parallel pair. A triangle and a parallel pair each have a connected spanning subgraph for every even set of odd vertices, so the parity lifting in Lemma~\ref{lem:reduced} applies.
		
		Contract this diamond to $z$ and delete its internal edges. The quotient is bridgeless, has minimum degree at least three, and $d(z)=5$. Suppose an outside neighbor $v$ of $U$ is incident with an edge having both ends outside $U$. Give one edge $zv$ weight one and all others weight zero. Lemma~\ref{lem5}(ii) gives a spanning positive even subgraph using $zv$. Lift through the diamond with the odd set prescribed by the selected boundary edges. The lifted subgraph has a component containing $U$ and $v$. At least eleven skeleton edges meet it, namely the five internal edges, the five boundary edges and the specified outside edge at $v$. This contradicts~\eqref{eq:three-cap}. If no such $v$ exists, every outside neighbor has all its edges to $U$. By connectedness these are all the outside vertices. With only five boundary edges and minimum degree three there can be just one. Hence $|E(B)|=10$.
		
		We have proved the claimed alternative. If $s\le10$, then $|V(B)|\le s$ and $|E(B)|=|V(B)|+s/2\le15$. If $|E(B)|\le10$, the degree bound gives $3|V(B)|\le20$. In either event there are at most ten branch vertices and fifteen skeleton edges.
		
		Finally, use Lemma~\ref{lem5}(ii) with the original weights to choose $F_0$ with $\sum_U W_U=w(F_0)+p_0\ge2n/3$. Let $m$ be its number of components. If $m=1$,~\eqref{eq:three-cap} gives $2n/3\le10$. If $m\ge2$, each component has $b\ge2$, $W_U\le8$ and $u(U)\ge2$, since positive even degrees give $j\ge|U|$. Thus $2m\le s$ when $s\le10$. In the other case there are at least $|V(B)|\ge m$ selected edges and at least $m$ edges between components. Hence $2m\le |E(B)|\le10$. In either case $m\le5$ and $2n/3\le8m\le40$, proving $n\le60$.
	\end{proof}

\end{document}